\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,array,xcolor,tikz,float}
\usepackage[margin=2.7cm]{geometry}
\usepackage[hidelinks]{hyperref}

\definecolor{newc}{HTML}{1F5FA8}
\definecolor{foundc}{HTML}{B3401F}
\colorlet{found}{foundc}
\tikzset{oldcircle/.style={black!38,line width=.35pt},newcircle/.style={newc,line width=1pt},
  givencircle/.style={black,line width=.8pt},pointlabel/.style={font=\footnotesize,inner sep=2.2pt}}
\newlength{\panelwidth}

\newcommand{\figdouble}{%
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=1.120]
\clip (-1.40,-2.72) rectangle (2.40,1.15);
\draw[newcircle] (0.0000,0.0000) circle (1.0000);
\fill[black] (0.0000,0.0000) circle (0.037);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.037);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{1.} Circle about $A$ through~$B$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=1.120]
\clip (-1.40,-2.72) rectangle (2.40,1.15);
\draw[oldcircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (1.0000,0.0000) circle (1.0000);
\fill[black] (0.0000,0.0000) circle (0.037);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.037);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\fill[found] (0.5000,0.8660) circle (0.049);
\node[pointlabel,found,above] at (0.5000,0.8660) {$C$};
\fill[found] (0.5000,-0.8660) circle (0.049);
\node[pointlabel,found,below] at (0.5000,-0.8660) {$D$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{2.} Circle about $B$ through~$A$: it gives $C$ and~$D$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=1.120]
\clip (-1.40,-2.72) rectangle (2.40,1.15);
\draw[oldcircle] (0.0000,0.0000) circle (1.0000);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[newcircle] (0.5000,-0.8660) circle (1.7321);
\fill[black] (0.0000,0.0000) circle (0.037);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.037);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\fill[black] (0.5000,0.8660) circle (0.037);
\node[pointlabel,above] at (0.5000,0.8660) {$C$};
\fill[black] (0.5000,-0.8660) circle (0.037);
\node[pointlabel,below] at (0.5000,-0.8660) {$D$};
\fill[found] (2.0000,0.0000) circle (0.049);
\node[pointlabel,found,right] at (2.0000,0.0000) {$E$};
\fill[found] (-1.0000,0.0000) circle (0.049);
\node[pointlabel,found,left] at (-1.0000,0.0000) {$F$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{3.} Circle about $D$ through~$C$: it gives $E$, with $AE=2AB$, and also~$F$.\par}
\end{minipage}%
\par}}

\newcommand{\figmidpoint}{%
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.800]
\clip (-3.10,-2.70) rectangle (2.35,2.10);
\draw[newcircle] (0.0000,0.0000) circle (1.0000);
\fill[black] (0.0000,0.0000) circle (0.052);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.052);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{1.} Circle about $A$ through~$B$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.800]
\clip (-3.10,-2.70) rectangle (2.35,2.10);
\draw[oldcircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (1.0000,0.0000) circle (1.0000);
\fill[black] (0.0000,0.0000) circle (0.052);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.052);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\fill[found] (0.5000,0.8660) circle (0.069);
\node[pointlabel,found,above left] at (0.5000,0.8660) {$C$};
\fill[found] (0.5000,-0.8660) circle (0.069);
\node[pointlabel,found,below left] at (0.5000,-0.8660) {$D$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{2.} Circle about $B$ through~$A$: it gives $C$ and~$D$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.800]
\clip (-3.10,-2.70) rectangle (2.35,2.10);
\draw[oldcircle] (0.0000,0.0000) circle (1.0000);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[newcircle] (0.5000,-0.8660) circle (1.7321);
\fill[black] (0.0000,0.0000) circle (0.052);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.052);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\fill[black] (0.5000,0.8660) circle (0.052);
\node[pointlabel,above left] at (0.5000,0.8660) {$C$};
\fill[black] (0.5000,-0.8660) circle (0.052);
\node[pointlabel,below left] at (0.5000,-0.8660) {$D$};
\fill[found] (-1.0000,0.0000) circle (0.069);
\node[pointlabel,found,left] at (-1.0000,0.0000) {$F$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{3.} Circle about $D$ through~$C$: it gives~$F$, on the line $AB$ with $FA=AB$.\par}
\end{minipage}%
\par}
\par\bigskip
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.800]
\clip (-3.10,-2.70) rectangle (2.35,2.10);
\draw[oldcircle] (0.0000,0.0000) circle (1.0000);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[oldcircle] (0.5000,-0.8660) circle (1.7321);
\draw[newcircle] (-1.0000,0.0000) circle (2.0000);
\fill[black] (0.0000,0.0000) circle (0.052);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.052);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\fill[black] (0.5000,0.8660) circle (0.052);
\node[pointlabel,above left] at (0.5000,0.8660) {$C$};
\fill[black] (0.5000,-0.8660) circle (0.052);
\node[pointlabel,below left] at (0.5000,-0.8660) {$D$};
\fill[black] (-1.0000,0.0000) circle (0.052);
\node[pointlabel,left] at (-1.0000,0.0000) {$F$};
\fill[found] (0.7500,0.9682) circle (0.069);
\node[pointlabel,found,above right] at (0.7500,0.9682) {$G$};
\fill[found] (0.7500,-0.9682) circle (0.069);
\node[pointlabel,found,below right] at (0.7500,-0.9682) {$H$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{4.} Circle about $F$ through~$B$: it cuts the second circle in $G$ and~$H$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.800]
\clip (-3.10,-2.70) rectangle (2.35,2.10);
\draw[oldcircle] (0.0000,0.0000) circle (1.0000);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[oldcircle] (0.5000,-0.8660) circle (1.7321);
\draw[oldcircle] (-1.0000,0.0000) circle (2.0000);
\draw[newcircle] (0.7500,0.9682) circle (1.0000);
\fill[black] (0.0000,0.0000) circle (0.052);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.052);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\fill[black] (0.5000,0.8660) circle (0.052);
\node[pointlabel,above left] at (0.5000,0.8660) {$C$};
\fill[black] (0.5000,-0.8660) circle (0.052);
\node[pointlabel,below left] at (0.5000,-0.8660) {$D$};
\fill[black] (-1.0000,0.0000) circle (0.052);
\node[pointlabel,left] at (-1.0000,0.0000) {$F$};
\fill[black] (0.7500,0.9682) circle (0.052);
\node[pointlabel,above right] at (0.7500,0.9682) {$G$};
\fill[black] (0.7500,-0.9682) circle (0.052);
\node[pointlabel,below right] at (0.7500,-0.9682) {$H$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{5.} Circle about $G$ through~$B$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.800]
\clip (-3.10,-2.70) rectangle (2.35,2.10);
\draw[oldcircle] (0.0000,0.0000) circle (1.0000);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[oldcircle] (0.5000,-0.8660) circle (1.7321);
\draw[oldcircle] (-1.0000,0.0000) circle (2.0000);
\draw[oldcircle] (0.7500,0.9682) circle (1.0000);
\draw[newcircle] (0.7500,-0.9682) circle (1.0000);
\fill[black] (0.0000,0.0000) circle (0.052);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\fill[black] (1.0000,0.0000) circle (0.052);
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\fill[black] (0.5000,0.8660) circle (0.052);
\node[pointlabel,above left] at (0.5000,0.8660) {$C$};
\fill[black] (0.5000,-0.8660) circle (0.052);
\node[pointlabel,below left] at (0.5000,-0.8660) {$D$};
\fill[black] (-1.0000,0.0000) circle (0.052);
\node[pointlabel,left] at (-1.0000,0.0000) {$F$};
\fill[black] (0.7500,0.9682) circle (0.052);
\node[pointlabel,above right] at (0.7500,0.9682) {$G$};
\fill[black] (0.7500,-0.9682) circle (0.052);
\node[pointlabel,below right] at (0.7500,-0.9682) {$H$};
\fill[found] (0.5000,0.0000) circle (0.069);
\node[pointlabel,found,above] at (0.5000,0.0000) {$M$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{6.} Circle about $H$ through~$B$: it meets the fifth again in~$M$, the midpoint.\par}
\end{minipage}%
\par}}

\newcommand{\figcentre}{%
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.790]
\clip (-2.50,-2.80) rectangle (3.00,2.80);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (-1.0000,0.0000) circle (1.4000);
\fill[black] (-1.0000,0.0000) circle (0.053);
\node[pointlabel,left] at (-1.0000,0.0000) {$A$};
\fill[black] (-0.0200,0.9998) circle (0.053);
\node[pointlabel,above right] at (-0.0200,0.9998) {$B$};
\fill[found] (-0.0200,-0.9998) circle (0.070);
\node[pointlabel,found,below right] at (-0.0200,-0.9998) {$B'$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{1.} Circle about $A$ through~$B$: it cuts the given circle again in~$B'$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.790]
\clip (-2.50,-2.80) rectangle (3.00,2.80);
\draw[oldcircle] (-1.0000,0.0000) circle (1.4000);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (-0.0200,0.9998) circle (1.4000);
\fill[black] (-1.0000,0.0000) circle (0.053);
\node[pointlabel,left] at (-1.0000,0.0000) {$A$};
\fill[black] (-0.0200,0.9998) circle (0.053);
\node[pointlabel,above right] at (-0.0200,0.9998) {$B$};
\fill[black] (-0.0200,-0.9998) circle (0.053);
\node[pointlabel,below right] at (-0.0200,-0.9998) {$B'$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{2.} Circle about $B$ through~$A$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.790]
\clip (-2.50,-2.80) rectangle (3.00,2.80);
\draw[oldcircle] (-1.0000,0.0000) circle (1.4000);
\draw[oldcircle] (-0.0200,0.9998) circle (1.4000);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (-0.0200,-0.9998) circle (1.4000);
\fill[black] (-1.0000,0.0000) circle (0.053);
\node[pointlabel,left] at (-1.0000,0.0000) {$A$};
\fill[black] (-0.0200,0.9998) circle (0.053);
\node[pointlabel,above right] at (-0.0200,0.9998) {$B$};
\fill[black] (-0.0200,-0.9998) circle (0.053);
\node[pointlabel,below right] at (-0.0200,-0.9998) {$B'$};
\fill[found] (0.9600,0.0000) circle (0.070);
\node[pointlabel,found,right] at (0.9600,0.0000) {$C$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{3.} Circle about $B'$ through~$A$: it meets the second again in~$C$.\par}
\end{minipage}%
\par}
\par\bigskip
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.790]
\clip (-2.50,-2.80) rectangle (3.00,2.80);
\draw[oldcircle] (-1.0000,0.0000) circle (1.4000);
\draw[oldcircle] (-0.0200,0.9998) circle (1.4000);
\draw[oldcircle] (-0.0200,-0.9998) circle (1.4000);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (0.9600,0.0000) circle (1.9600);
\fill[black] (-1.0000,0.0000) circle (0.053);
\node[pointlabel,left] at (-1.0000,0.0000) {$A$};
\fill[black] (-0.0200,0.9998) circle (0.053);
\node[pointlabel,above right] at (-0.0200,0.9998) {$B$};
\fill[black] (-0.0200,-0.9998) circle (0.053);
\node[pointlabel,below right] at (-0.0200,-0.9998) {$B'$};
\fill[black] (0.9600,0.0000) circle (0.053);
\node[pointlabel,right] at (0.9600,0.0000) {$C$};
\fill[found] (-0.5000,1.3077) circle (0.070);
\node[pointlabel,found,above left] at (-0.5000,1.3077) {$D$};
\fill[found] (-0.5000,-1.3077) circle (0.070);
\node[pointlabel,found,below left] at (-0.5000,-1.3077) {$D'$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{4.} Circle about $C$ through~$A$: it cuts the first in $D$ and~$D'$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.790]
\clip (-2.50,-2.80) rectangle (3.00,2.80);
\draw[oldcircle] (-1.0000,0.0000) circle (1.4000);
\draw[oldcircle] (-0.0200,0.9998) circle (1.4000);
\draw[oldcircle] (-0.0200,-0.9998) circle (1.4000);
\draw[oldcircle] (0.9600,0.0000) circle (1.9600);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (-0.5000,1.3077) circle (1.4000);
\fill[black] (-1.0000,0.0000) circle (0.053);
\node[pointlabel,left] at (-1.0000,0.0000) {$A$};
\fill[black] (-0.0200,0.9998) circle (0.053);
\node[pointlabel,above right] at (-0.0200,0.9998) {$B$};
\fill[black] (-0.0200,-0.9998) circle (0.053);
\node[pointlabel,below right] at (-0.0200,-0.9998) {$B'$};
\fill[black] (0.9600,0.0000) circle (0.053);
\node[pointlabel,right] at (0.9600,0.0000) {$C$};
\fill[black] (-0.5000,1.3077) circle (0.053);
\node[pointlabel,above left] at (-0.5000,1.3077) {$D$};
\fill[black] (-0.5000,-1.3077) circle (0.053);
\node[pointlabel,below left] at (-0.5000,-1.3077) {$D'$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{5.} Circle about $D$ through~$A$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.790]
\clip (-2.50,-2.80) rectangle (3.00,2.80);
\draw[oldcircle] (-1.0000,0.0000) circle (1.4000);
\draw[oldcircle] (-0.0200,0.9998) circle (1.4000);
\draw[oldcircle] (-0.0200,-0.9998) circle (1.4000);
\draw[oldcircle] (0.9600,0.0000) circle (1.9600);
\draw[oldcircle] (-0.5000,1.3077) circle (1.4000);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (-0.5000,-1.3077) circle (1.4000);
\fill[black] (-1.0000,0.0000) circle (0.053);
\node[pointlabel,left] at (-1.0000,0.0000) {$A$};
\fill[black] (-0.0200,0.9998) circle (0.053);
\node[pointlabel,above right] at (-0.0200,0.9998) {$B$};
\fill[black] (-0.0200,-0.9998) circle (0.053);
\node[pointlabel,below right] at (-0.0200,-0.9998) {$B'$};
\fill[black] (0.9600,0.0000) circle (0.053);
\node[pointlabel,right] at (0.9600,0.0000) {$C$};
\fill[black] (-0.5000,1.3077) circle (0.053);
\node[pointlabel,above left] at (-0.5000,1.3077) {$D$};
\fill[black] (-0.5000,-1.3077) circle (0.053);
\node[pointlabel,below left] at (-0.5000,-1.3077) {$D'$};
\fill[found] (0.0000,0.0000) circle (0.070);
\node[pointlabel,found,above right] at (0.0000,0.0000) {$O$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{6.} Circle about $D'$ through~$A$: it meets the fifth again in~$O$, the centre.\par}
\end{minipage}%
\par}}

\newcommand{\figsquare}{%
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.880]
\clip (-1.55,-2.75) rectangle (3.40,2.75);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (1.0000,0.0000) circle (1.0000);
\fill[black] (0.0000,0.0000) circle (0.048);
\node[pointlabel,left] at (0.0000,0.0000) {$O$};
\fill[black] (1.0000,0.0000) circle (0.048);
\node[pointlabel,right] at (1.0000,0.0000) {$A$};
\fill[found] (0.5000,0.8660) circle (0.062);
\node[pointlabel,found,above right] at (0.5000,0.8660) {$B$};
\fill[found] (0.5000,-0.8660) circle (0.062);
\node[pointlabel,found,below right] at (0.5000,-0.8660) {$C$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{1.} Circle about $A$ through~$O$: it cuts the given circle in $B$ and~$C$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.880]
\clip (-1.55,-2.75) rectangle (3.40,2.75);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (0.5000,-0.8660) circle (1.0000);
\fill[black] (0.0000,0.0000) circle (0.048);
\node[pointlabel,left] at (0.0000,0.0000) {$O$};
\fill[black] (1.0000,0.0000) circle (0.048);
\node[pointlabel,right] at (1.0000,0.0000) {$A$};
\fill[black] (0.5000,0.8660) circle (0.048);
\node[pointlabel,above right] at (0.5000,0.8660) {$B$};
\fill[black] (0.5000,-0.8660) circle (0.048);
\node[pointlabel,below right] at (0.5000,-0.8660) {$C$};
\fill[found] (1.5000,-0.8660) circle (0.062);
\node[pointlabel,found,below right] at (1.5000,-0.8660) {$D$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{2.} Circle about $C$ through~$O$: it meets the first again in~$D$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.880]
\clip (-1.55,-2.75) rectangle (3.40,2.75);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[oldcircle] (0.5000,-0.8660) circle (1.0000);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (0.5000,0.8660) circle (1.7321);
\fill[black] (0.0000,0.0000) circle (0.048);
\node[pointlabel,left] at (0.0000,0.0000) {$O$};
\fill[black] (1.0000,0.0000) circle (0.048);
\node[pointlabel,right] at (1.0000,0.0000) {$A$};
\fill[black] (0.5000,0.8660) circle (0.048);
\node[pointlabel,above right] at (0.5000,0.8660) {$B$};
\fill[black] (0.5000,-0.8660) circle (0.048);
\node[pointlabel,below right] at (0.5000,-0.8660) {$C$};
\fill[black] (1.5000,-0.8660) circle (0.048);
\node[pointlabel,below right] at (1.5000,-0.8660) {$D$};
\fill[found] (-1.0000,-0.0000) circle (0.062);
\node[pointlabel,found,left] at (-1.0000,-0.0000) {$G$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{3.} Circle about $B$ through~$C$: it gives~$G$, opposite to~$A$.\par}
\end{minipage}%
\par}
\par\bigskip
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.880]
\clip (-1.55,-2.75) rectangle (3.40,2.75);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[oldcircle] (0.5000,-0.8660) circle (1.0000);
\draw[oldcircle] (0.5000,0.8660) circle (1.7321);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (1.5000,-0.8660) circle (1.7321);
\fill[black] (0.0000,0.0000) circle (0.048);
\node[pointlabel,left] at (0.0000,0.0000) {$O$};
\fill[black] (1.0000,0.0000) circle (0.048);
\node[pointlabel,right] at (1.0000,0.0000) {$A$};
\fill[black] (0.5000,0.8660) circle (0.048);
\node[pointlabel,above right] at (0.5000,0.8660) {$B$};
\fill[black] (0.5000,-0.8660) circle (0.048);
\node[pointlabel,below right] at (0.5000,-0.8660) {$C$};
\fill[black] (1.5000,-0.8660) circle (0.048);
\node[pointlabel,below right] at (1.5000,-0.8660) {$D$};
\fill[black] (-1.0000,-0.0000) circle (0.048);
\node[pointlabel,left] at (-1.0000,-0.0000) {$G$};
\fill[found] (2.2247,0.7071) circle (0.062);
\node[pointlabel,found,above right] at (2.2247,0.7071) {$E$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{4.} Circle about $D$ through~$O$: it meets the third in~$E$, and $AE=\sqrt2\,OA$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.880]
\clip (-1.55,-2.75) rectangle (3.40,2.75);
\draw[oldcircle] (1.0000,0.0000) circle (1.0000);
\draw[oldcircle] (0.5000,-0.8660) circle (1.0000);
\draw[oldcircle] (0.5000,0.8660) circle (1.7321);
\draw[oldcircle] (1.5000,-0.8660) circle (1.7321);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (1.0000,0.0000) circle (1.4142);
\draw[found,line width=.9pt] (1.0000,0.0000)--(-0.0000,1.0000)--(-1.0000,-0.0000)--(-0.0000,-1.0000)--cycle;
\fill[black] (0.0000,0.0000) circle (0.048);
\node[pointlabel,left] at (0.0000,0.0000) {$O$};
\fill[black] (1.0000,0.0000) circle (0.048);
\node[pointlabel,right] at (1.0000,0.0000) {$A$};
\fill[black] (0.5000,0.8660) circle (0.048);
\node[pointlabel,above right] at (0.5000,0.8660) {$B$};
\fill[black] (0.5000,-0.8660) circle (0.048);
\node[pointlabel,below right] at (0.5000,-0.8660) {$C$};
\fill[black] (1.5000,-0.8660) circle (0.048);
\node[pointlabel,below right] at (1.5000,-0.8660) {$D$};
\fill[black] (-1.0000,-0.0000) circle (0.048);
\node[pointlabel,left] at (-1.0000,-0.0000) {$G$};
\fill[black] (2.2247,0.7071) circle (0.048);
\node[pointlabel,above right] at (2.2247,0.7071) {$E$};
\fill[found] (-0.0000,1.0000) circle (0.062);
\node[pointlabel,found,above left] at (-0.0000,1.0000) {$P$};
\fill[found] (-0.0000,-1.0000) circle (0.062);
\node[pointlabel,found,below left] at (-0.0000,-1.0000) {$Q$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{5.} Circle about $A$ through~$E$: it cuts the given circle in $P$ and~$Q$. The square is $APGQ$.\par}
\end{minipage}%
\par}}

\newcommand{\figlattice}{\begin{tikzpicture}[scale=1.25]
\clip (-1.75,-1.35) rectangle (2.75,1.35);
\draw[black!18] (-6,-3.4641)--(6,-3.4641);
\draw[black!18] (-7.0000,-5.1962)--(-1.0000,5.1962);
\draw[black!18] (-7.0000,5.1962)--(-1.0000,-5.1962);
\draw[black!18] (-6,-2.5981)--(6,-2.5981);
\draw[black!18] (-6.0000,-5.1962)--(0.0000,5.1962);
\draw[black!18] (-6.0000,5.1962)--(0.0000,-5.1962);
\draw[black!18] (-6,-1.7321)--(6,-1.7321);
\draw[black!18] (-5.0000,-5.1962)--(1.0000,5.1962);
\draw[black!18] (-5.0000,5.1962)--(1.0000,-5.1962);
\draw[black!18] (-6,-0.8660)--(6,-0.8660);
\draw[black!18] (-4.0000,-5.1962)--(2.0000,5.1962);
\draw[black!18] (-4.0000,5.1962)--(2.0000,-5.1962);
\draw[black!18] (-6,0.0000)--(6,0.0000);
\draw[black!18] (-3.0000,-5.1962)--(3.0000,5.1962);
\draw[black!18] (-3.0000,5.1962)--(3.0000,-5.1962);
\draw[black!18] (-6,0.8660)--(6,0.8660);
\draw[black!18] (-2.0000,-5.1962)--(4.0000,5.1962);
\draw[black!18] (-2.0000,5.1962)--(4.0000,-5.1962);
\draw[black!18] (-6,1.7321)--(6,1.7321);
\draw[black!18] (-1.0000,-5.1962)--(5.0000,5.1962);
\draw[black!18] (-1.0000,5.1962)--(5.0000,-5.1962);
\draw[black!18] (-6,2.5981)--(6,2.5981);
\draw[black!18] (0.0000,-5.1962)--(6.0000,5.1962);
\draw[black!18] (0.0000,5.1962)--(6.0000,-5.1962);
\draw[black!18] (-6,3.4641)--(6,3.4641);
\draw[black!18] (1.0000,-5.1962)--(7.0000,5.1962);
\draw[black!18] (1.0000,5.1962)--(7.0000,-5.1962);
\fill (0.0000,0.0000) circle (.045);
\fill (1.0000,0.0000) circle (.045);
\fill (0.5000,0.8660) circle (.045);
\fill (0.5000,-0.8660) circle (.045);
\fill (2.0000,0.0000) circle (.045);
\fill (-1.0000,0.0000) circle (.045);
\fill (-0.5000,0.8660) circle (.045);
\fill (-0.5000,-0.8660) circle (.045);
\fill (1.5000,0.8660) circle (.045);
\fill (1.5000,-0.8660) circle (.045);
\node[pointlabel,below left] at (0.0000,0.0000) {$A$};
\node[pointlabel,below right] at (1.0000,0.0000) {$B$};
\fill[found] (.5,0) circle (.045);
\node[pointlabel,found,above] at (.5,0) {$M$};
\end{tikzpicture}}

\newcommand{\figmm}{%
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.500]
\clip (-2.00,-3.00) rectangle (3.60,3.00);
\draw[oldcircle] (0.0000,0.0000) circle (1.6000);
\draw[oldcircle] (1.6000,0.0000) circle (1.6000);
\draw[newcircle] (0.8000,1.3856) circle (1.3358);
\draw[newcircle] (0.8000,-1.3856) circle (2.1344);
\draw[black!55,dashed] (0.0000,0.0000)--(-0.2000,0.5000) (1.6000,0.0000)--(1.8000,0.5000);
\fill[black] (0.0000,0.0000) circle (0.084);
\node[pointlabel,below left] at (0.0000,0.0000) {$e$};
\fill[black] (1.6000,0.0000) circle (0.084);
\node[pointlabel,below right] at (1.6000,0.0000) {$c$};
\fill[black] (-0.2000,0.5000) circle (0.084);
\node[pointlabel,left] at (-0.2000,0.5000) {$d$};
\fill[black] (0.8000,1.3856) circle (0.084);
\node[pointlabel,above right] at (0.8000,1.3856) {$p$};
\fill[black] (0.8000,-1.3856) circle (0.084);
\node[pointlabel,below right] at (0.8000,-1.3856) {$p'$};
\fill[found] (1.8000,0.5000) circle (0.110);
\node[pointlabel,found,right] at (1.8000,0.5000) {$f$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{(a)} Carrying a distance: $cf=ed$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=1.050]
\clip (-1.25,-1.45) rectangle (2.00,1.45);
\draw[newcircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (1.0000,0.0000) circle (0.8944);
\draw[black!30] (-1.25,0)--(2.00,0);
\fill[black] (0.0000,0.0000) circle (0.040);
\node[pointlabel,below left] at (0.0000,0.0000) {$0$};
\fill[black] (1.0000,0.0000) circle (0.040);
\node[pointlabel,below right] at (1.0000,0.0000) {$1$};
\fill[black] (0.6000,0.8000) circle (0.040);
\node[pointlabel,above] at (0.6000,0.8000) {$z$};
\fill[found] (0.6000,-0.8000) circle (0.052);
\node[pointlabel,found,below] at (0.6000,-0.8000) {$\bar z$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{(b)} The conjugate.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.950]
\clip (-0.60,-0.75) rectangle (2.50,2.55);
\draw[newcircle] (1.0000,0.3000) circle (1.0440);
\draw[newcircle] (0.3000,1.0000) circle (1.0440);
\draw[black!55,dashed] (0,0)--(1,.3)--(1.3,1.3)--(.3,1)--cycle;
\fill[black] (0.0000,0.0000) circle (0.044);
\node[pointlabel,below left] at (0.0000,0.0000) {$0$};
\fill[black] (1.0000,0.3000) circle (0.044);
\node[pointlabel,below right] at (1.0000,0.3000) {$z$};
\fill[black] (0.3000,1.0000) circle (0.044);
\node[pointlabel,above left] at (0.3000,1.0000) {$w$};
\fill[found] (1.3000,1.3000) circle (0.058);
\node[pointlabel,found,above right] at (1.3000,1.3000) {$z+w$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{(c)} The sum: radii $|w|$ and $|z|$.\par}
\end{minipage}%
\par}
\par\bigskip
{\centering \begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.950]
\clip (-1.40,-1.60) rectangle (2.60,1.60);
\draw[newcircle] (0.0000,0.0000) circle (1.2369);
\draw[newcircle] (1.2000,0.3000) circle (1.2369);
\fill[black] (0.0000,0.0000) circle (0.044);
\node[pointlabel,left] at (0.0000,0.0000) {$0$};
\fill[black] (1.2000,0.3000) circle (0.044);
\node[pointlabel,right] at (1.2000,0.3000) {$z$};
\fill[found] (0.3402,1.1892) circle (0.058);
\node[pointlabel,found,above] at (0.3402,1.1892) {$\omega z$};
\fill[found] (0.8598,-0.8892) circle (0.058);
\node[pointlabel,found,below] at (0.8598,-0.8892) {$\bar\omega z$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{(d)} Rotations by $\pm60^\circ$.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.950]
\clip (-1.30,-1.75) rectangle (2.40,1.85);
\draw[oldcircle] (0.5500,0.2500) circle (0.6042);
\draw[givencircle] (0.0000,0.0000) circle (1.0000);
\draw[newcircle] (0.5212,0.8535) circle (1.0000);
\draw[newcircle] (0.9857,-0.1685) circle (1.0000);
\draw[black!30] (-1.30,0)--(2.40,0);
\fill[black] (0.0000,0.0000) circle (0.044);
\node[pointlabel,below left] at (0.0000,0.0000) {$0$};
\fill[black] (0.5500,0.2500) circle (0.044);
\node[pointlabel,below right] at (0.5500,0.2500) {$z$};
\fill[black] (0.5212,0.8535) circle (0.044);
\node[pointlabel,above left] at (0.5212,0.8535) {$u$};
\fill[black] (0.9857,-0.1685) circle (0.044);
\node[pointlabel,below right] at (0.9857,-0.1685) {$v$};
\fill[found] (1.5068,0.6849) circle (0.058);
\node[pointlabel,found,right] at (1.5068,0.6849) {$1/\bar z$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{(e)} The inverse in the unit circle.\par}
\end{minipage}%
\hspace{.02\textwidth}%
\begin{minipage}[t]{\panelwidth}\centering
\begin{tikzpicture}[scale=0.580]
\clip (-2.30,-2.30) rectangle (4.30,2.75);
\draw[newcircle] (0.0000,0.0000) circle (2.0000);
\draw[newcircle] (2.0000,0.0000) circle (2.0000);
\draw[black!30] (-2.30,0)--(4.30,0);
\fill[black] (0.0000,0.0000) circle (0.072);
\node[pointlabel,below left] at (0.0000,0.0000) {$0$};
\fill[black] (2.0000,0.0000) circle (0.072);
\node[pointlabel,below right] at (2.0000,0.0000) {$x-1$};
\fill[found] (1.0000,1.7321) circle (0.095);
\node[pointlabel,found,above right] at (1.0000,1.7321) {$\tfrac{x-1}2+i\sqrt x$};
\end{tikzpicture}
\par\vspace{2pt}{\footnotesize \textbf{(f)} A square root: radii $\tfrac{x+1}2$ (here $x=3$).\par}
\end{minipage}%
\par}}

\newcommand{\q}[1]{\guillemotleft\,#1\,\guillemotright}
\newcommand{\leancommit}{2bf2310953}
\newcommand{\lean}[2]{\href{https://github.com/LeanPool/lean-pool/blob/\leancommit/LeanPool/MohrMascheroni/#1.lean}{\texttt{#2}}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}\newtheorem*{remark}{Remark}

\title[The least number of circles]{The least number of circles\\in four constructions with the compass alone}
\author{Michel Hua}
\address{Independent researcher, Paris, France}
\thanks{ORCID 0009-0002-8304-0683. This text and the Lean proofs it cites were written by Claude (Anthropic) under the author's direction.}
\date{28 December 2026}
\subjclass[2020]{51M15; 01A45, 01A55, 68V20}
\keywords{Mohr--Mascheroni theorem, compass alone, Napoleon's problem, geometrography, lower bound, formal proof, Lean}

\begin{document}
\begin{abstract}
With the compass alone, how few circles are enough? Three are needed to double a segment, six to find the midpoint of two points, and five for the square inscribed in a circle whose centre is known. For the centre of a circle from two of its points, six are enough whenever the arc between them exceeds about $29^\circ$, and no construction with five works at all these positions; at some particular positions fewer circles do. The constructions that reach these numbers are not ours, and each is drawn here one circle at a time. What we add is the proof that fewer circles do not suffice, even with a compass that keeps its opening. For the doubling and the midpoint the proof is by hand: the first points lie on a triangular lattice, and the same argument gives six circles for the point at $\frac1n$ of a segment, for every $n\ge2$. For the centre and the square it rests on an exact computation. All the lower bounds are proved in Lean~4, and a floating-point enumeration agrees with them.
\end{abstract}
\maketitle

\section{The question}

Mohr in 1672 and Mascheroni in 1797 showed that every point constructed with ruler and compass can be constructed with the compass alone. Their books give constructions. How long the shortest one is belongs to another kind of question, and it was asked later.

Lemoine's geometrography, at the end of the nineteenth century, gave each construction a number of elementary operations and looked for the smallest one known. Adler, who has a chapter on it, also mentions the plainer habit of counting the lines and circles drawn \cite[\S\S 54--55]{adler}. Hudson counted circles in 1916, for constructions with the compass alone. Of one with five circles she wrote that it \q{is as short as any}, and of another: \q{I have not been able to reduce the number of circles below seventeen} \cite[pp.~131--132, 143]{hudson}. Cheney improved several of these counts in 1953 and ended with this remark: \q{There is a challenge in the fact that further simplifications have not in all cases been proved impossible} \cite[p.~32]{cheney}. Lemoine had already written that no criterion tells whether a solution is the simplest possible \cite[p.~41]{lemoine}, and Hudson that, except in easy cases, a construction can only be called as simple as any known one \cite[p.~114]{hudson}.

A shorter construction shows that an old one was not the best. To show that none is shorter, one has to go through everything that a compass can do. We do so for four classical problems.

\begin{theorem}\label{main}
With the compass alone, the least number of circles is
\begin{enumerate}
\item three to double a segment $AB$, that is, to find the point $E$ of the line $AB$ with $AE=2AB$ beyond~$B$;
\item six to find the midpoint of two points;
\item six to find the centre of a drawn circle of radius $r$ from two of its points $A$, $B$, for a construction that has to succeed whenever $A$ and $B$ are not opposite and $AB>\tfrac12 r$, that is, whenever the arc $AB$ exceeds about $29^\circ$; five are not enough at one position of this kind (Section~\ref{centre}), though fewer may be at some others;
\item five to find the four vertices of a square inscribed in a drawn circle, from its centre and one of its points. The drawn circle is not counted.
\end{enumerate}
These numbers are the same for a compass that closes when it is lifted and for one that keeps its opening. At least six circles are needed, too, for the point at $\frac1n$ of a segment, for every $n\ge2$.
\end{theorem}

We have found no published proof that any of these numbers is the least, in the works cited here or in those searched without full access, such as Quemper de Lanascol's \emph{G\'eom\'etrie du compas} \cite{lanascol}; Becker's article of 1964, which follows Cheney's in the same journal, proves the theorem of Mohr and Mascheroni by reflections in lines and counts no circles \cite{becker}. We do not claim that there is none.

One publication comes close: the \emph{On-Line Encyclopedia of Integer Sequences} has, since 2025, the number of points that can be reached from two points with $n$ circles or fewer, found by enumeration up to $n=6$ \cite{oeis}. A companion sequence, of the distances, shows that the distance $2AB$ first appears with three circles, which settles the first item for the compass that closes \cite{oeisd}. A list of those points would settle the second as well. An undated series of essays on the web, without an author's name, reports an exhaustive search in floating-point arithmetic, with the compass that closes: three circles for the doubling, six for the midpoint, and six for the centre of a circle when the arc between the two points is a generic one \cite{matpic}. The essays themselves note that rounding to seven decimals and leaving aside the points more than twenty radii away make it short of a proof. Our numbers agree with theirs. One lower bound of this kind has been published: Styer found, by an exhaustive search in Maple, that seven circles are needed to trisect a segment with the compass alone, and gave a construction with seven \cite{styer}. On the circle through three points, the editor of \emph{Crux Mathematicorum}, after a construction in ten circles, doubted that there is a simple way to decide whether ten is the least \cite{crux}.

An appendix recalls the proof of the theorem of Mohr and Mascheroni, as it is done in Lean, since the counts rest on the same definitions.

\section{The rules}

At the start some points are given, and in the last two problems a circle is already drawn. One step is to draw a circle. Its centre is a point already known, and its radius is the distance between two known points. After each step, the points where the new circle meets those already drawn become known. Only drawn circles are counted. Marking a point, or carrying an opening, is free.

This compass keeps its opening. The classical one closes when it is lifted, so its circle has to go through a known point: the radius is measured from the centre. Whatever the closing compass does, the other can do with the same circles. A lower bound proved for the compass that keeps its opening therefore holds for both. In the other direction, every construction drawn below uses circles through known points only, and is open to both.

No point may be chosen at will. This matters for the centre of a circle, where the books often start from a circle of arbitrary radius. Here the constructions have only the points given and those that follow from them.

In the drawings, the circle of the step is blue, the circles drawn before it are grey, a circle given at the start is black, and the points found at the step are red.

\section{Doubling a segment: three circles}

\begin{figure}[H]
\figdouble
\caption{The double of $AB$ in three circles.}\label{f:double}
\end{figure}

Take $AB=1$. The triangles $ABC$ and $ABD$ are equilateral, so $CD=\sqrt3$. The third circle has centre $D$ and radius $\sqrt3$. The point $E$ of the line $AB$ at distance $1$ from $B$ satisfies $DE^2=\frac94+\frac34=3$, and so it lies on this circle and on the second one (Figure~\ref{f:double}). By symmetry the point $F$, on the other side, is found with it.

The books walk around the circle. Mohr carries the opening $AB$ three times along the circle of centre $A$, to reach the point opposite to~$B$ \cite[I, Prop.~4]{mohr}. That makes four circles, and Mascheroni \cite[no.~64]{mascheroni}, Adler \cite[no.~141]{adler} and Hudson \cite[p.~135]{hudson} have the same four. The three circles of Figure~\ref{f:double} are in a solution printed in 1910, to a problem asking for the midpoint of two points with the compass alone \cite{zmnu}: the circle about one of the two points of intersection, through the other, doubles the segment. Cheney gives them again in 1953, without a reference \cite[p.~26]{cheney}.

\emph{Two are not enough.} With two points there is only one distance, so the first two circles are the one about $A$ through $B$ and the one about $B$ through~$A$. They give the points $C$ and $D$ and no other.

\section{The midpoint: six circles}

\begin{figure}[H]
\figmidpoint
\caption{The midpoint of $AB$ in six circles.}\label{f:midpoint}
\end{figure}

The first three circles are those of the doubling, used on the side of~$A$. In the last picture of Figure~\ref{f:midpoint}, the triangles $BGM$ and $BFG$ are isosceles, with equal sides $GB=GM$ and $FB=FG$, and they share the angle at~$B$. They are therefore similar, and $BM:BG=BG:BF=1:2$. The whole construction, in these six circles, is the 1910 solution already mentioned, which presents it as one of Mascheroni's \cite{zmnu}. In Mascheroni it is the fifth solution \cite[no.~66]{mascheroni}, and the first method of Adler for a part $\frac1n$ of a segment \cite[no.~142]{adler}. Both double the segment in four circles, which makes seven in all; with the doubling in three, six remain. Mohr has three constructions of the midpoint \cite[I, Prop.~15]{mohr}. By our count the first takes twelve circles.

\subsection*{Five are not enough}

\begin{figure}[H]
\centering\figlattice
\caption{The points that can be reached with three circles.}\label{f:lattice}
\end{figure}

\begin{lemma}\label{lattice}
Let $AB=1$. The points that can be reached from $A$ and $B$ with three circles or fewer all belong to the triangular lattice generated by $A$, $B$ and~$C$.
\end{lemma}
\begin{proof}
After two circles the points are at most $A$, $B$, $C$, $D$. Their distances are $1$ and $\sqrt3$. A third circle, if it is a new one, thus has one of these points for centre and one of these radii: there are six cases. Take $A=(0,0)$ and $B=(1,0)$.
\begin{itemize}
\item About $C$ or $D$ with radius $\sqrt3$: the new points are $(2,0)$ and $(-1,0)$.
\item About $C$ or $D$ with radius $1$: the new points are $(-\frac12,\pm\frac{\sqrt3}2)$ and $(\frac32,\pm\frac{\sqrt3}2)$, with $+$ for $C$ and $-$ for~$D$.
\item About $A$ with radius $\sqrt3$: the new points are $(\frac32,\pm\frac{\sqrt3}2)$. About $B$ with the same radius: $(-\frac12,\pm\frac{\sqrt3}2)$.
\end{itemize}
All of them are points of the lattice, ten in all with the first four (Figure~\ref{f:lattice}).
\end{proof}

Let $u$ be the vector from $A$ to $B$ and $v$ the vector from $A$ to~$C$. The square of the length of $au+bv$ is $a^2+ab+b^2$. Between two points of the lattice $a$ and $b$ are integers, and the square of the distance is an integer. From the midpoint $M$ to a point of the lattice, the vector is $(a-\frac12)u+bv$, and the square of the distance is
\[
\frac{(2a-1)^2+(2a-1)(2b)+(2b)^2}4 .
\]
The numerator is odd, so this is never an integer.

Now consider the first four circles of any construction. Each is drawn from points reached with three circles or fewer. Its centre is a point of the lattice, and the square of its radius is an integer. It does not go through~$M$. To be found, however, $M$ has to lie on two circles with different centres. These are at the earliest the fifth and the sixth.\qed

\begin{remark}
The same argument applies to the point $N$ at $\frac1n$ of the segment for every $n\ge2$. The square of its distance to a point of the lattice is $\frac{k}{n^2}$, where $k=(na-1)^2+(na-1)(nb)+(nb)^2$ leaves the remainder $1$ when divided by~$n$. So no part $\frac1n$ of a segment can be found with fewer than six circles. This is proved in Lean too (Section~\ref{lean}). For $n=3,4,5,6$, six are not enough either, by the computation of Section~\ref{comp}; for $n=3$ seven are needed and enough, by Styer's search \cite{styer}.
\end{remark}

\section{The centre of a circle: six circles}\label{centre}

\begin{figure}[H]
\figcentre
\caption{The centre of the black circle in six circles, from two of its points $A$ and~$B$.}\label{f:centre}
\end{figure}

This is often called Napoleon's problem, a name also given to the inscribed square. The construction of Figure~\ref{f:centre} is the second method of Adler, who obtains it by inversion \cite[no.~159, p.~119]{adler}. He draws the first circle about a point of the given one with a radius chosen at will; taking it through the second given point removes every choice. Kostovskii gives the same six circles, with the condition that the auxiliary radius exceeds half the radius of the given circle \cite[Problem~19]{kostovskii}. Mascheroni's construction takes nine circles, starts from a point and a radius chosen at will, and carries two openings \cite[no.~142; no.~143 in Carette's translation]{mascheroni}. The line $AC$ is an axis of the figure and contains the centre~$O$. The points $B$ and $B'$ are common to the given circle and to the first circle, of radius $AB$. The point $C$ is the reflection of $A$ in the line $BB'$, and $AC=AB^2/r$. The last three circles carry out the same step from~$C$: they give the point $O$ of the axis with $AO=AB^2/AC=r$.

As a chord, $AB$ is at most $2r$. The circles meet as required when $AB>\frac12r$ and $A$ and $B$ are not opposite. If they are opposite, $AB=2r$ and the first circle touches the given one at a single point. For $AB\le\frac12r$ the fourth does not cut the first in two points.

\subsection*{Five are not enough, for some positions}
As before, $O$ has to lie on two circles drawn in the construction, since it is the centre of the given one and not a point of it. It is therefore enough to find a position of $A$ and $B$ for which none of the first four circles can go through~$O$. One such position is, with $r=625$ and $O$ at the origin,
\[
A=(625,0),\qquad B=(-375,500),
\]
where $AB\approx1.79\,r$. One position is enough: a construction with five circles that worked whenever $AB>\frac12r$, $A$ and $B$ not opposite, would work for this one. There is no lattice here, and the verification is a computation. After two circles there are nine cases to consider. For each one, all the third circles and all the points they give are listed, and it is checked that no distance between two of these points is equal to the distance of one of them to~$O$. This is done in Lean (Section~\ref{lean}).

\subsection*{The number depends on the position}
The six of Theorem~\ref{main} is the least number for a construction that works for all the positions it allows. For particular ones, fewer circles may do.
\begin{itemize}
\item If $AB=r$, two are enough: the circle about $A$ through $B$ and the circle about $B$ through~$A$ both go through~$O$.
\item If the arc $AB$ is $100^\circ$, so that $AB\approx1.53\,r$, four are enough with a compass that keeps its opening. The circles about $A$ and $B$ with radius $AB$ cut the given one again at $-100^\circ$ and $200^\circ$ from~$A$. These two points are $60^\circ$ apart, and their distance is~$r$. The circles about $A$ and $B$ with this opening meet in~$O$.
\end{itemize}
Whoever holds the compass does not know that the position is a special one. We do not know for which positions five circles suffice.

\section{The inscribed square: five circles}

\begin{figure}[H]
\figsquare
\caption{The square inscribed in the black circle, from its centre $O$ and its point $A$, in five circles, after Cheney.}\label{f:square}
\end{figure}

Mohr takes six circles \cite[I, Prop.~11]{mohr}: three to go from a point of the circle to the opposite one, two to find a point at the distance $r\sqrt2$ from the centre, and one to carry this distance on the circle. Mascheroni also takes six \cite[no.~27]{mascheroni}. In both, the last circle is drawn with an opening carried from elsewhere. Cheney gives the five of Figure~\ref{f:square} \cite[pp.~26--27]{cheney}. His idea is to make the length $r\sqrt2$ start from a vertex of the square.

With $r=1$, $O=(0,0)$ and $A=(1,0)$, we have $B,C=(\frac12,\pm\frac{\sqrt3}2)$ and $D=(\frac32,-\frac{\sqrt3}2)$. The third and fourth circles have radius $\sqrt3$. The middle of their centres $B$ and $D$ is $A$, and $BD=2$. Hence $AE^2=3-1=2$. The fifth circle, of radius $\sqrt2$ about $A$, cuts the given circle in $(0,\pm1)$. The point $G=(-1,0)$ is on the third circle, since $BG^2=\frac94+\frac34=3$. There is another construction in five circles, in which the last one is drawn with an opening carried from elsewhere \cite{wiki}. It is the one verified in Lean. With the compass that closes, the five circles are those of Cheney.

\subsection*{Four are not enough}
Suppose that four circles are enough. The vertices found at the fourth step lie on the fourth circle, which meets the given one in two points at most. So after three circles, $A$ and at least one other vertex are already known.

Take $r=1$, $O=0$ and $A=1$, in complex numbers. The only distance known at the start is $1$, so the first circle is the one about $A$ through $O$, which gives $\frac12(1\pm i\sqrt3)$. The distances are then $1$ and $\sqrt3$, and there are six ways to draw a second circle: about $O$ or $A$ with radius $\sqrt3$, or about one of the two new points with radius $1$ or $\sqrt3$. Going through all the third circles, one finds that the points of the given circle known after three circles are $\pm1$ and $\frac12(\pm1\pm i\sqrt3)$, together with the points cut by the circles of radius $\sqrt3$ about $\frac12(3\pm i\sqrt3)$ and by the circle of radius $2$ about~$2$. Their abscissas are
\[
\pm1,\quad \pm\tfrac12,\quad \tfrac14,\quad \tfrac1{12}\bigl(3\pm\sqrt{33}\bigr),
\]
all in $\mathbb Q(\sqrt{33})$, and the absolute values of their ordinates are $0$, $\frac{\sqrt3}2$, $\frac{\sqrt{15}}4$ and $\frac1{12}(3\sqrt{11}\pm\sqrt3)$, of which only $0$ is in $\mathbb Q(\sqrt{33})$. If $z$ and $iz$ were both known, the abscissa of $iz$ would be $-\operatorname{Im}z$: this is impossible if $\operatorname{Im}z\ne0$, and if $\operatorname{Im}z=0$ the abscissa of $iz$ is $0$, which is not in the list. So no two known points are neighbouring vertices of an inscribed square, and the other vertex is $-1$. The fourth circle would then have to go through $i$ and $-i$. Its centre would be a known point of the real axis, that is $-1$, $0$, $1$ or $2$, and its radius $1$, $\sqrt2$ or $\sqrt5$. With radius $1$ it is the given circle; and no two points known after three circles are at distance $\sqrt2$ or $\sqrt5$. The lists of this paragraph come from going through the third circles, which is the part not done by hand: Lean checks the same facts, exactly for two circles and with intervals for the third (Section~\ref{lean}), and the program of Section~\ref{comp} finds the same lists. With them, the rest is checked on the page.

\section{The proofs in Lean}\label{lean}

The four parts of Theorem~\ref{main} are proved in Lean~4 with mathlib \cite{mathlib}, in a project of the shared library Lean Pool \cite{pool}. The rules are the definition \lean{Count}{Drawn}: a list of circles, each with a known centre and with the distance of two known points for radius. The statements are \lean{Minimal}{isLeast\_double}, \lean{Minimal}{isLeast\_midpoint}, \lean{Minimal}{isLeast\_center} and \lean{Minimal}{isLeast\_square}. Each says that the number is enough and that no smaller one is. The theorem of Mohr and Mascheroni itself had already been proved in Lean by Wang, by inversion, in real Euclidean planes \cite{wang}; the project proves it again over $\mathbb C$ by fields (Appendix~\ref{app}), and adds the counts.

The lower bounds follow the same plan in the last three cases.
\begin{enumerate}
\item All the constructions with two circles are listed. Up to repetitions there are one for the midpoint, nine for the centre and six for the square. The coordinates are numbers $a+b\sqrt3$ with $a$ and $b$ rational, and the list is checked exactly.
\item For each of them and each third circle, the new points are enclosed in small rectangles with rational sides. Two numbers are shown to be different by showing that their intervals have no common point.
\item The conclusion is drawn from the fact that a new point needs two circles, as above.
\end{enumerate}
These verifications are run by the kernel of Lean itself, and no external program is trusted. The proof by hand of the midpoint was found afterwards. It is now in Lean as well, for the point at $\frac1n$ of a segment and every $n\ge2$: \lean{Lattice}{six\_le\_of\_constructibleIn\_part}, with the midpoint as the case $n=2$. It uses no intervals. The kernel only checks the list of the ten points of Figure~\ref{f:lattice}. Cheney's square is not in Lean, and its verification is the short calculation given above. That the numbers are the same for the compass that closes follows from the remark of Section~2 and is not a separate statement in Lean.

\section{Counting all the constructions}\label{comp}

As a check, we enumerated the constructions with an ordinary program, in floating-point arithmetic and independently of Lean. What follows is a numerical result and not a proof. The program, \texttt{count.py}, is attached to this article, with \texttt{figures.py}, which computes every point of the drawings and stops if a construction misses its target. Both are in Python~3 and use its standard library only. The program starts from the given points (and the given circle), and adds one circle at a time in every possible way: a known centre, and for radius a known distance, or, for the compass that closes, the distance to a known point. After each circle it adds the points where the new circle meets those drawn before. Two points, or two circles, are taken to be the same when their coordinates agree to seven decimals, and two sets of circles that are the same set are counted once. The target is then looked for among the points of each set.

\begin{table}[H]
\centering\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
circles & 0 & 1 & 2 & 3 & 4 & 5\\
\midrule
compass that closes & 2 & 2 & 4 & 10 & 52 & 1704\\
compass that keeps its opening & 2 & 2 & 4 & 10 & 86 & 5896\\
\bottomrule
\end{tabular}
\medskip
\caption{Number of points that can be reached from two points.}\label{t:points}
\end{table}

The first line of Table~\ref{t:points} agrees with the published sequence \cite{oeis}. The second shows what the opening kept is worth: nothing up to three circles, and more and more afterwards.

For the midpoint, there are twelve sets of six circles that give it. The symmetries of the figure group them into three. They are the same twelve for the two compasses, so the opening kept is of no use here. The construction of Figure~\ref{f:midpoint} is one of the three. In the two others, the fifth circle is the one about $H$ through $B$. It cuts the first again in a point $K$, and the sixth, about $K$ through $F$, goes through~$M$. They differ in the side of $AB$ on which the centre of the third circle is taken. For the square, there are $28$ sets of five circles with the compass that closes, and $856$ with the other.

We also tried the five circles that Hudson uses to draw, with the closing compass, the circle about a given point $C$ with the radius $AB$. For the two positions of $A$, $B$, $C$ that we tested, four were not enough. Her \q{as short as any} is confirmed there.

\section{What the old constructions cost}

\begin{table}[H]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{3.6cm}c@{}}
\toprule
problem & older counts & reached by & least\\
\midrule
double of a segment & 4 (Mohr; Mascheroni; Adler; Hudson) & 1910 solution (Cheney, 1953) & 3\\
midpoint & 7 (Mascheroni, fifth solution; Adler); 12 (Mohr, first method) & 1910 solution & 6\\
centre of a circle & 9, with a point and a radius chosen at will (Mascheroni) & Adler, 1906 & 6\\
inscribed square & 6 (Mohr; Mascheroni) & Cheney, 1953 & 5\\
\bottomrule
\end{tabular}
\medskip
\caption{Circles in the constructions we have read, by the rules of Section~2.}\label{t:old}
\end{table}

The counts for Mohr, Mascheroni and Adler are ours, made on their text (Table~\ref{t:old}). \q{Reached by} names the oldest source that we have read, which need not be the first. The centre was thus found in the least number of circles long before it could be said to be the least, while the double gave up one circle in 1910 and the square one to Cheney. Neither Mohr nor Mascheroni was looking for the smallest number of circles, and their constructions should not be judged by it.

Cheney's table leaves other cases, which are open as far as we know: nine circles, with the closing compass, to bisect an arc whose centre is known, four for the intersection of a line with a circle, nine for that of two lines, seven for the sides of the regular pentagon and decagon. The method applies to them in principle. The number of cases grows quickly, as Table~\ref{t:points} shows, and nine circles are out of reach of a plain enumeration.

\paragraph{Acknowledgements.} The author thanks C. Vuong, who in conversation recalled the beauty of the construction that solves Napoleon's problem.

\appendix
\section{The theorem of Mohr and Mascheroni}\label{app}

This appendix follows the proof in Lean of the project \cite{pool}, file \lean{Theorem}{Theorem.lean} and the files it uses. Points are complex numbers. A point is \emph{constructible with the compass} from a set $S$ if it is in $S$, or is a point common to two circles with different centres, each drawn about a constructible point through another constructible point: the compass closes when it is lifted. A point is \emph{constructible with ruler and compass} if it is in $S$, or is common to two different lines through constructible points, to such a line and a circle, or to two circles; here a circle has a constructible centre and, for radius, the distance of two constructible points.

\begin{theorem}[Mohr, Mascheroni]\label{mm}
From any set of points, the points constructible with the compass alone are those constructible with ruler and compass.
\end{theorem}

One inclusion is clear. For the other, if $S$ has at most one point nothing else can be constructed, so let $a\ne b$ be in~$S$. The proof has four steps.

\begin{figure}[H]
\figmm
\caption{The constructions of the proof of Theorem~\ref{mm}. In (a), the two circles in blue meet again in~$f$; in (b)--(f), the point in red is found by the two circles in blue. In (e) the unit circle is in black.}\label{f:mm}
\end{figure}

\emph{1. The compass that closes carries a distance} (\lean{Basic}{CompassConstructible.rigid}; Figure~\ref{f:mm}\,(a)). Given constructible points $c,d,e$, the circles about $e$ through $c$ and about $c$ through $e$ meet in the two apexes $p,p'$ of the equilateral triangles on $ce$. The circles about $p$ and $p'$ through $d$ meet again in the reflection $f$ of $d$ in the perpendicular bisector of $ce$, and $cf=ed$. This is Euclid's proposition I.2 without the ruler. So the circle about $c$ with radius $de$ may be drawn: it is the circle about $c$ through~$f$.

\emph{2. A frame.} Let $K$ be the set of the complex numbers $w$ for which $a+(b-a)w$ is constructible with the compass. The map $w\mapsto a+(b-a)w$ multiplies distances by $|b-a|$, so by step~1 the set $K$ contains $0$ and $1$ and every point common to two circles with centres in $K$ and radii distances of points of~$K$ (\lean{Theorem}{compassClosed\_frame}).

\emph{3. $K$ is a field, closed under conjugation and under the square roots of its nonnegative real numbers} (\lean{Field}{Field.lean}). Each operation is a few circles (Figure~\ref{f:mm}\,(b)--(f)):
\begin{itemize}
\item $\bar z$: the circles about $0$ and $1$ through $z$;
\item $\omega z$ with $\omega=e^{\pm i\pi/3}$: the circles about $0$ through $z$ and about $z$ through $0$;
\item $z+w$ for $z\ne w$: the circle about $z$ of radius $|w|$ and the circle about $w$ of radius $|z|$ (a parallelogram); then $2z=\omega z+(\bar\omega z+z)$, since $\omega+\bar\omega=1$, and $-z$ from the circles about $0$ of radius $|z|$ and about $z$ of radius $|2z|$;
\item $1/z$: if $|z|>\frac12$, the circle about $z$ through $0$ cuts the unit circle in two points, and the circles about them through $0$ meet again in $1/\bar z$, the inverse of $z$ in the unit circle; in general $1/z=n\cdot\overline{1/\overline{nz}}$ with $n$ a whole number such that $|nz|>\frac12$;
\item products, from inverses: $\frac z2=1/(2\cdot\frac1z)$, $z^2=\bigl(\frac1z-\frac1{z+1}\bigr)^{-1}-z$ and $zw=\frac12\bigl((z+w)^2-z^2-w^2\bigr)$;
\item $\sqrt x$ for $x\ge0$ real in $K$: the circles about $0$ and about $x-1$ of radius $\frac{x+1}2$ meet in $\frac{x-1}2+i\sqrt x$, so $i\sqrt x\in K$ (for $x=1$, take $x=4$ and halve); then $i\in K$ and $\sqrt x=-i\cdot i\sqrt x$.
\end{itemize}

\emph{4. Such a field contains the intersections of its lines and circles} (\lean{EuclideanField}{EuclideanField.lean}). The real and imaginary parts of its elements are in it, as $\frac{z+\bar z}2$ and $\frac{z-\bar z}{2i}$. The point common to two lines solves two linear equations with coefficients in the field. A point common to a line and a circle, or to two circles, solves a quadratic equation whose discriminant is a nonnegative real number of the field, and its square root is in the field.

By induction on a construction with ruler and compass, every point of it has its coordinate in~$K$, with step~1 for the circles and step~4 for the lines (\lean{Theorem}{compassConstructible\_iff}). \qed

With $S=\{0,1\}$ the proof gives more: the points constructible with the compass are the numbers that lie in every subfield of $\mathbb C$ containing $i$, the conjugates of its elements and the square roots of its nonnegative real elements (\lean{Theorem}{compassConstructible\_zero\_one\_iff}).

\begin{remark}
Adler \cite{adler} and Wang \cite{wang} deal with the lines by inversion, which turns them into circles through the centre of inversion; Becker \cite{becker} by reflections in them. Here only points are inverted, once, in the unit circle, to obtain $1/z$; the lines are never drawn nor inverted, and are dealt with by the algebra of step~4.
\end{remark}

\end{document}